\documentclass[reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=6.3in,textheight=8.9in,centering,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}

\title{Higher ramification and the least genus of one-point covers}
\author{Axiom Math}
\subjclass[2020]{Primary 14H30; Secondary 11S15, 14G17, 20C20}
\keywords{One-point covers, wild ramification, lower ramification groups, minimum genus, quasi-$p$ groups}
\date{}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\cE}{\mathcal E}
\begin{document}

\begin{abstract}
We prove that if a Galois cover of the projective line in characteristic $p>0$ is branched at a single point with inertia a $p$-group, and its group $G$ has a nonzero representation of dimension $l$ in characteristic $p$ without nonzero invariant vectors, then the higher ramification groups satisfy a lower bound depending only on $l$ and $p$. When the cover has genus $g\ge2$, this gives $|G|\le 24l\,2^l(g-1)$. We also determine exactly how the least genus with prescribed inertia changes when an elementary abelian $p$-group is adjoined as a direct factor, compute the least genus for families of semidirect products with a fixed action, and show that a formula of Pries and Stevenson for the least genus fails for a quaternion group. This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $k$ be an algebraically closed field of characteristic $p>0$. A \emph{one-point cover} is a finite separable $G$-Galois map $\pi\colon Y\to X=\mathbb P^1_k$, with $Y$ a smooth projective connected curve, that is branched at exactly one value, which we take to be $\infty$. By Raynaud's proof of Abhyankar's conjecture for the affine line \cite{R}, a nontrivial finite group is the group of a one-point cover exactly when it is quasi-$p$, that is, generated by its $p$-subgroups. Much less is known about the inertia groups, their higher ramification groups and the least genus of $Y$. Harbater, Obus, Pries and Stevenson \cite[Question~8.1, p.~32]{HOPS} start with a group $G$ and a subgroup $I$ that occur as the group and an inertia group of a one-point cover, and ask which filtrations and jumps occur and how small the genus can be. Gruendken, Hall-Seelig, Im, Ozman, Pries and Stevenson \cite[Introduction, p.~2]{GHIOPS} fix a quasi-$p$ group but allow the inertia to vary. Pries and Stevenson \cite[Question~6.5, p.~14]{PS} ask for the smallest \emph{positive} genus of a $G$-Galois cover of a fixed curve with branch locus contained in a fixed finite set. We treat their case of the projective line and the single branch value $\infty$.

\subsection{Higher ramification}
Fix a one-point cover, write $P$ for the inertia group at a chosen point above $\infty$, and $P_i$ for its lower ramification groups, recalled in Section~\ref{sec:lattice}. A pair $(G,P)$ is \emph{realizable} if some one-point cover with group $G$ has inertia conjugate to $P$. We call the inertia \emph{purely wild} if $P$ is a $p$-group, not necessarily a Sylow subgroup of $G$. The genus is that of $Y$, not of an affine model. Put
\[
 e\coloneqq|P|,\quad H\coloneqq P_2,\quad h\coloneqq|H|,\quad S\coloneqq\sum_{i\ge2}(|P_i|-1),\qquad
 D\coloneqq\frac{S+h-1}{e},\quad \delta\coloneqq\frac{2g(Y)-2}{|G|}.
\]
The term for $P_2$ occurs twice in $eD$, because $eD$ is the pole order of an element of trace one from the completed local field to the fixed field of $P_2$ (Lemma~\ref{lem:local-trace}).

\begin{theorem}\label{thm:filtration}
Suppose the inertia is purely wild, and let $V$ be a nonzero finite-dimensional $kG$-module with $V^G=0$. Then $l\coloneqq\dim_kV\ge2$. For $n\ge1$ define
\[
 A_p(n)\coloneqq\max_{0\le s\le n,\ s\in\mathbb Z}
 \frac{1-s/p}{2^{n-s}-1+s},\qquad
 \kappa_{p,l}\coloneqq\max\left\{\frac1{2^{l-1}-1},\ \frac1{l-1}-\frac1p\right\}.
\]
In every genus,
\begin{equation}\label{eq:D-bound}
 D\ge A_p(l-1)\ge\kappa_{p,l}.
\end{equation}
More precisely, if $V|_P$ has a filtration with $n+1$ nonzero successive quotients on each of which $P$ acts trivially, then \eqref{eq:D-bound} holds with $A_p(n)$ in place of $A_p(l-1)$. For $g(Y)\ge2$,
\begin{equation}\label{eq:delta-bound}
 \delta\ge\frac{A_p(l-1)}6\ge\frac{\kappa_{p,l}}6
 \ge\frac{1}{6(2^{l-1}-1)}\ge\frac1{12l\,2^l}.
\end{equation}
The invariant space $V^P$ is nonzero.
\end{theorem}

For example, $A_5(2)=2/5$, whereas $\kappa_{5,3}=1/3$. The two terms of $\kappa_{p,l}$ arise by iterating each of two local estimates separately, and the intermediate values of $s$ combine them.

A module as in Theorem~\ref{thm:filtration} exists exactly when $G$ is not a $p$-group, and it can be taken of dimension at most $m$ if $G$ embeds in $\GL_m(k)$ (Corollary~\ref{cor:modules}). In genus at least two the theorem gives $|G|\le24l\,2^l(g(Y)-1)$, and $|G|\le24(l-1)(g(Y)-1)$ when $p\ge2(l-1)$ (Corollary~\ref{cor:numerical}). Genus zero never occurs under these hypotheses, and genus one only for $p\in\{2,3\}$ (Proposition~\ref{prop:normal-generation}). Section~\ref{sec:boundaries} shows that the bound for $\delta$ fails in genus one, that for mixed inertia no positive lower bound for $\delta$ in terms of $l$ alone holds uniformly in $p$, and that without the module there is no linear bound for $|G|$ in terms of the genus at fixed $p$.

\subsection{Exact minima}
For a realizable pair $(G,P)$ let $\mu(G,P)$ be the least genus of a one-point cover with group $G$ and inertia conjugate to $P$, and let $\mu(G)$ be the least genus of a one-point cover with group $G$, with inertia unrestricted. A Galois extension of local fields is \emph{weakly ramified} if its second lower ramification group is trivial.

\begin{theorem}\label{thm:product}
Let $(G,P)$ be a realizable pair with $P$ a $p$-group, and let $R$ be an elementary abelian $p$-group of order $r$. Then $(G\times R,P\times R)$ is realizable and
\begin{equation}\label{eq:product}
 \mu(G\times R,P\times R)=r\mu(G,P)+(r-1)([G:P]-1).
\end{equation}
A cover $Y$ with group $G\times R$ and inertia conjugate to $P\times R$ minimizes the genus exactly when $Y/R$ minimizes it for $(G,P)$ and $Y\to Y/R$ is weakly ramified at every point above $\infty$. At a minimum, write $I$ for the inertia group of $Y$ at a point above $\infty$ and $\bar I$ for the inertia group of $Y/R$ at its image. Then projection identifies
\begin{equation}\label{eq:filtration-projection}
 I_j\ \simeq\ \bar I_{\,1+\lceil(j-1)/r\rceil}\qquad(j\ge2).
\end{equation}
\end{theorem}

For certain semidirect products the group determines the inertia. If $G=N\rtimes Q$ is quasi-$p$, with $N\ne1$ finite abelian of order prime to $p$ and $Q$ a finite $p$-group, then every one-point cover with group $G$ has inertia conjugate to $Q$ (Theorem~\ref{thm:forced-inertia}). Together with Theorem~\ref{thm:product} this gives exact values for fixed actions.

\begin{corollary}\label{cor:minima}
Let $G=N\rtimes Q$ be quasi-$p$, with $N\ne1$ finite abelian of order prime to $p$ and $Q$ a finite $p$-group. Then for every elementary abelian $p$-group $R$ of order $r$,
\begin{equation}\label{eq:mu-product-fixed}
 \mu(G\times R)=r\mu(G)+(r-1)(|N|-1).
\end{equation}
In particular fix a prime $\ell\ne p$. For odd $p$, let $N$ be a finite abelian $\ell$-group with $\dim_{\mathbb F_\ell}N/\ell N=\ord_p(\ell)$, and fix any action making $G=N\rtimes C_p$ quasi-$p$. For $p=2$, take $G=C_\ell\rtimes C_2$ with inversion. In these cases respectively the exact minima are
\begin{equation}\label{eq:exact-minima}
 \mu(G\times R)=
 \begin{cases}
 1+|N|\big(r(p-1)/2-1\big), &p\text{ odd},\\
 1+\ell(r-1), &p=2.
 \end{cases}
\end{equation}
At the minimum the inertia group $I$ satisfies $|I_0|=|I_1|=pr$, and $|I_j|=p$ for $2\le j\le1+r$ if $p$ is odd, or for $2\le j\le1+2r$ if $p=2$. All later lower groups are trivial.
\end{corollary}

For odd $p$ and an $\ell$-group $N$ whose Frattini quotient has rank $\ord_p(\ell)$, with $N\rtimes C_p$ quasi-$p$, Pries and Stevenson \cite[Proposition~6.7]{PS} state that the least genus is $1+|N|(p-3)/2$.

\begin{proposition}\label{prop:quaternion}
The fixed-group formula in \cite[Proposition~6.7, statement p.~14, proof p.~15]{PS} for odd $p$ and an $\ell$-group $N$ of Frattini rank $\ord_p(\ell)$ holds for abelian $N$ under the stated quasi-$p$ hypothesis, but fails for $Q_8\rtimes C_3$ in characteristic three, with $C_3$ cyclically permuting $i,j,k$ in the quaternion group.
\end{proposition}

The formula predicts genus one for $Q_8\rtimes C_3$, but the quotient map $Y\to Y/Q_8$ of such a cover would be an étale $Q_8$-cover of a curve of genus one, which is impossible. Thus the abelian hypothesis in \eqref{eq:exact-minima} cannot be replaced by the same condition on the Frattini rank.

\subsection{Method of proof}
Theorem~\ref{thm:filtration} compares a global determinant degree with the poles needed for a local invariant basis. The $G$-invariants of $\pi_*\mathcal O_Y\otimes_kV$ form a vector bundle on $\mathbb P^1$ without global sections, so its degree is at most $-l$ and any $l$ integral invariant columns at $\infty$ have determinant of valuation at least $el$. On the other hand, a filtration of $V|_P$ with trivial quotients allows us to build an invariant frame block by block. Each block solves an additive cocycle equation, and its poles are then reduced by subtracting elements of the base field, using an element of trace one to the fixed field of $P_2$ whose pole is measured by $D$. If $D<A_p(n)$, the frame can be made integral with too small a determinant.

The exact formula of Theorem~\ref{thm:product} comes from attaining the lower bound for the relative different of $Y\to Y/R$ by a weakly ramified extension, obtained by adjoining Artin--Schreier extensions with a simple pole at $\infty$. For Corollary~\ref{cor:minima} the base minima come from étale covers of an Artin--Schreier curve, built from the abelian quotient of its fundamental group.

\subsection{Relation to previous work}
Raynaud's theorem \cite{R} determines which groups occur for covers of the affine line. For the prescribed data of \cite[Question~8.1]{HOPS}, Theorem~\ref{thm:filtration} and the bound \eqref{eq:genus-S0} below give necessary conditions on the filtration and a lower bound for the genus. Starting from a realizable pair, \eqref{eq:product} gives the exact minimum for the product pair in terms of the original minimum, and \eqref{eq:filtration-projection} describes the minimizing filtration under projection. For the questions in \cite[Introduction, p.~2]{GHIOPS} and \cite[Question~6.5]{PS}, the lower bound \eqref{eq:mu-lower} of Theorem~\ref{thm:forced-inertia} allows arbitrary inertia, and in the two families of \eqref{eq:exact-minima} we obtain the minimum for each fixed group.

A second distinction concerns the choice of action. For odd $p$, Gruendken and coauthors \cite[Theorem~4.2]{GHIOPS} obtain $1+\ell^{\ord_p(\ell)}(p-3)/2$ by minimizing over groups $(C_\ell)^b\rtimes C_p$ with both the positive rank $b$ and the action allowed to vary. Kumar and Mandal \cite[Proposition~5.4, Remark~5.5 and Theorem~5.6]{KM} fix an admissible rank for the elementary abelian kernel and minimize over actions of a cyclic complement whose order is a power of $p$. In \eqref{eq:product} the original action stays fixed as we adjoin an elementary abelian direct factor. Proposition~\ref{prop:quaternion} contradicts the nonabelian assertion of \cite[Proposition~6.7, statement p.~14, proof p.~15]{PS}, whose proof uses a free nonabelian pro-$\ell$ quotient of the fundamental group of the base curve. Our construction in Lemma~\ref{lem:base-covers} uses only the free abelian quotient.

\subsection{Organization}
Section~\ref{sec:lattice} proves the global lattice bound and the local estimates, and Section~\ref{sec:descent} combines them by triangular descent to prove Theorem~\ref{thm:filtration}. Section~\ref{sec:dimensions} derives bounds in terms of representation dimensions and ramification jumps. Section~\ref{sec:forced} treats semidirect products with forced inertia, and Section~\ref{sec:product} proves Theorem~\ref{thm:product} and Corollary~\ref{cor:minima}. Section~\ref{sec:boundaries} shows that the hypotheses of Theorem~\ref{thm:filtration} are needed and proves Proposition~\ref{prop:quaternion}.

\section{The global lattice and the local trace}\label{sec:lattice}

We compare the degree of a determinant on the base with the pole orders of a local invariant basis.

Write $L/K$ for the completed extension at the chosen point above $\infty$. It is totally ramified with group the point stabilizer, since both residue fields are $k$. On such complete fields $F$ we use integer-valued valuations $v_F$ for which uniformizers have value one, with $v_F(0)=+\infty$. A group element $g$ acts on a column $w$ over $L$ by $w\mapsto\rho(g)g(w)$, where $g$ acts entrywise and $\rho$ is the given representation in a fixed basis of $V$.

\begin{lemma}\label{lem:lattice}
For a one-point cover with arbitrary inertia $I$ of order $e$, and $V$ as in Theorem~\ref{thm:filtration}, put $\cE\coloneqq(\pi_*\mathcal O_Y\otimes_kV)^G$. The $\mathcal O_L$-span of $(\mathcal O_L\otimes_kV)^I$ has colength $-e\deg\cE\ge el$ in $\mathcal O_L\otimes_kV$. Any $l$ integral invariant columns with nonzero determinant have determinant valuation at least this colength.
\end{lemma}

\begin{proof}
Invariants are the kernel of the single map with components $g-1$ for all $g\in G$, hence commute with flat base change. The sheaf $\cE$ is coherent and torsion free, thus locally free on the smooth curve $X$. Over the unbranched open set, pull back along the finite étale $G$-torsor itself. The torsor splits into copies indexed by $G$, permuted regularly, and a diagonal invariant tuple is freely specified by its identity component. By faithful flatness $\cE$ has rank $l$ and the evaluation map
\[
 \pi^*\cE\longrightarrow\mathcal O_Y\otimes_kV
\]
is an isomorphism there. It is injective everywhere, since its kernel is torsion in a vector bundle. As $Y$ is proper and connected, $H^0(X,\cE)=V^G=0$, and therefore $\deg\cE+l=\dim H^0(X,\cE)-\dim H^1(X,\cE)\le0$. Indeed, clearing poles in a rational frame gives an injection $\mathcal O_X(-\mathfrak b)^l\to\cE$ for some effective divisor $\mathfrak b$, whose cokernel has length $\deg\cE+l\deg\mathfrak b$ by determinants over discrete valuation rings, and $\dim H^0-\dim H^1$ of $\mathcal O_X(-\mathfrak b)$ is $1-\deg\mathfrak b$ on the line.

Completion at $\infty$ is flat. The completed finite algebra is the product of the completed local rings above $\infty$, by the Chinese remainder theorem modulo powers of a parameter. Projecting an invariant tuple to the chosen component identifies it with an $I$-invariant column, whose translates, well defined exactly by stabilizer invariance, are the other components. Thus the completed image of the evaluation map is the asserted span. Its colength $c$ is the same at all $|G|/e$ points above $\infty$, by equivariance. The cokernel of the evaluation map has degree $-|G|\deg\cE$, so $(|G|/e)c=-|G|\deg\cE$. Finally, $l$ independent integral invariant columns span a sublattice of the image, whose colength is the valuation of their determinant. This proves both assertions.
\end{proof}

For a totally ramified Galois group $\Gamma$ of complete discretely valued fields with residue field $k$, a uniformizer $\varpi$ of the top field and valuation $v$, put $i_\Gamma(\sigma)\coloneqq v(\sigma\varpi-\varpi)$ for $\sigma\in\Gamma$, so that the lower ramification groups are $\Gamma_j=\{\sigma:i_\Gamma(\sigma)\ge j+1\}$ for $j\ge0$. A change of uniformizer is an invertible power series over $k$ and preserves this value. In particular $v(\sigma b-b)\ge i_\Gamma(\sigma)$ for every integral $b$, by taking differences of power series. The action on the linear term has kernel $\Gamma_1$ and image in $k^\times$ of order prime to $p$. For $j\ge1$, taking the coefficient of $\varpi^{j+1}$ in $\sigma\varpi-\varpi$ embeds $\Gamma_j/\Gamma_{j+1}$ in $(k,+)$, by composition of series. Thus $\Gamma_1$ is a $p$-group, and $\Gamma_1=\Gamma$ when $\Gamma$ is a $p$-group. Lower groups of subgroups are intersections.

\begin{lemma}\label{lem:local-trace}
Let $L/K$ be a totally ramified Galois extension of complete Laurent series fields with constant field $k$, whose group $P$ is a $p$-group, and define $e$, $h$, $S$ and $D$ from $P$ as in the introduction. For $J\triangleleft P$ and $g\notin J$,
\begin{equation}\label{eq:quotient-displacement}
 i_{P/J}(gJ)=\frac1{|J|}\sum_{\sigma\in gJ} i_P(\sigma).
\end{equation}
In particular, for $H=P_2$ the extension $M=L^H$ of $K$ is weakly ramified. There is $z\in L$ with $\Tr_{L/M}z=1$ and $-v_L(z)=S+h-1$.
\end{lemma}

\begin{proof}
Formula \eqref{eq:quotient-displacement} is Herbrand's lemma \cite[Ch.~IV, \S1, Prop.~3]{Serre}, stated there for Galois extensions of complete discretely valued fields with separable residue extension, with the factor $1/e_{L/L^J}=1/|J|$. For $J=H$ every element outside $H$ has $i_P=2$, proving weak ramification.

Let $\varpi$ be an $L$-uniformizer, put $F(T)=\prod_{\sigma\in H}(T-\sigma\varpi)\in M[T]$ and set $z=\varpi^{h-1}/F'(\varpi)$. Lagrange interpolation of $T^{h-1}$ at the $h$ distinct roots of $F$, comparing leading coefficients, gives $\sum_{\sigma\in H}\sigma(z)=1$. Moreover
\[
 v_L(F'(\varpi))=\sum_{1\ne \sigma\in H}i_P(\sigma)=2(h-1)+S,
\]
by counting each lower level and using $P_j\subseteq H$ for $j\ge2$. This proves the pole formula, also for $H=1$ and $H=P$. The same interpolation construction for the full group gives an element of trace one from $L$ to $K$.
\end{proof}

\begin{lemma}\label{lem:weak-descent}
Let $M/K$ be a weakly ramified, totally ramified Galois extension of $p$-power degree $e_M$ of complete Laurent series fields with constant field $k$. Let $y\in M$ and $0\le E<e_M$, and suppose that $-v_M(\sigma y-y)\le E$ for every automorphism $\sigma$ of $M$ over $K$. Then there exists $b\in K$ with
\[
 -v_M(y-b)\le\min\{(e_M+E)/2,\ E+e_M/p\}.
\]
\end{lemma}

\begin{proof}
For $e_M=1$ take $b=y$. Otherwise let $\zeta$ be the reciprocal of an $M$-uniformizer. Then $\sigma\zeta=\zeta+c_\sigma+O(\zeta^{-1})$ with $e_M$ distinct constants $c_\sigma\in k$, since the constants add under composition and their kernel is the second lower group. From the principal part of $y$ in $\zeta$ subtract $k$-multiples of negative powers of a uniformizer of $K$ to cancel \emph{every} positive exponent divisible by $e_M$, in descending order. This works because the $j$-th negative power has leading exponent $je_M$ and changes no higher coefficient. The total subtraction lies in $K$ and leaves the differences $\sigma y-y$ unchanged.

If no positive exponent remains we are done. For each remaining term $d_i\zeta^i$ set $q_i=p^{v_p(i)}$. Since $e_M\nmid i$, we have $q_i\le e_M/p$. Taking the $q_i$-th power first in the expansion of $\sigma\zeta^i$, the leading possible term of the difference is
\[
 d_i(i/q_i)c_\sigma^{q_i}\zeta^{i-q_i}.
\]
At $\eta=\max_i(i-q_i)\ge0$ the coefficient of $\zeta^\eta$ in $\sigma y-y$ is a nonzero polynomial in $c_\sigma$ of degree less than $e_M$, because the tied indices have distinct $q_i$ and each $i/q_i$ is nonzero in $k$. Integral terms contribute no constant to their differences. Some $c_\sigma$ therefore gives a nonzero coefficient, so $\eta\le E$. Let $i_0$ be the largest remaining exponent. Then $i_0-q_{i_0}\le E<e_M$. If $i_0>e_M$, then $i_0-e_M$ is a positive multiple of $q_{i_0}$ smaller than $q_{i_0}$, which is impossible, and $i_0=e_M$ was removed. Hence $q_{i_0}\le e_M-i_0$ by divisibility, and also $q_{i_0}\le e_M/p$. Substitution gives both bounds.
\end{proof}

\begin{lemma}\label{lem:descent-step}
In the setting of Lemma~\ref{lem:local-trace} write $\lambda(y)\coloneqq-v_L(y)/e$ for $y\in L$. If $u\ge0$, $u+D<1$ and $\lambda(gy-y)\le u$ for all $g\in P$, then some $b\in K$ satisfies
\begin{equation}\label{eq:descent-step}
 \lambda(y-b)\le\min\{(1+u+D)/2,\ u+D+1/p\}.
\end{equation}
\end{lemma}

\begin{proof}
Put $\tilde y=\Tr_{L/M}(zy)$ with $z$ from Lemma~\ref{lem:local-trace}. Since $\tilde y-y=\sum_{\sigma\in H}\sigma(z)(\sigma y-y)$, we have $\lambda(\tilde y-y)\le u+D$. The same bound holds for $g\tilde y-\tilde y=g(\tilde y-y)+(gy-y)+(y-\tilde y)$. On $M$ the function $\lambda$ equals $-v_M/e_M$ with $e_M=[M:K]=e/h$. Apply Lemma~\ref{lem:weak-descent} to $\tilde y$ with $E=e_M(u+D)<e_M$ and divide by $e_M$. Adding $y-\tilde y$ does not enlarge either bound, since both are at least $u+D$.
\end{proof}

\section{Triangular descent}\label{sec:descent}

A filtration of the restricted module allows us to construct invariant vectors successively while controlling their poles.

\begin{lemma}\label{lem:triangular}
In the setting of Lemma~\ref{lem:descent-step}, suppose $V$, as in Theorem~\ref{thm:filtration}, has a $P$-stable filtration $0=V_{-1}\subsetneq V_0\subsetneq\cdots\subsetneq V_n=V$ with $n\ge1$ and with trivial action on each successive quotient. If $D<A_p(n)$, there is, in a constant basis adapted to the filtration, an upper block unitriangular matrix $\Omega$ over $L$ with $\rho(g)g(\Omega)=\Omega$ for $g\in P$, all of whose entries have $\lambda<1$, and whose first block of columns is constant.
\end{lemma}

\begin{proof}
Choose $s$ for which $D<(1-s/p)/(2^{n-s}-1+s)$. Starting from $u_0=0$, perform $s$ iterations of $u\mapsto u+D+1/p$, and then $n-s$ iterations of $u\mapsto(1+u+D)/2$. This gives
\[
 u_n=2^{s-n}s(D+1/p)+(1-2^{s-n})(1+D)<1,
\]
by precisely the strict inequality just chosen. Both maps send inputs $\ge1$ to outputs $\ge1$, and each output is $\ge1$ if its input plus $D$ is $\ge1$. Thus $u_j+D<1$ for every $j<n$, all the $u_j$ are $<1$, and the sequence is nondecreasing.

In an adapted basis the matrices $\rho(g)$ are upper block unitriangular. For a column belonging to block $\beta$, start with its standard basis vector in that block and zeros in later blocks. Suppose that for some $i<\beta$ the blocks after the $i$-th already give a tail $w$ that is invariant modulo $V_i$, with the entries of its block $j$ of pole at most $u_{\beta-j}$. Modulo $V_{i-1}$, the next block $y$ must satisfy
\[
 g(y)-y=\xi_g\coloneqq-\sum_{j>i}\rho(g)_{ij}g(w_j).
\]
As $\rho(g)$ is constant, the coordinates of $\xi_g$ have poles at most $u_{\beta-i-1}$. Multiplying the block matrices and using the invariance of the tail gives $\xi_{gf}=\xi_g+g(\xi_f)$ for $g,f\in P$. For $\theta$ with $\Tr_{L/K}\theta=1$, which exists by Lemma~\ref{lem:local-trace}, a solution is
\[
 y=-\sum_{f\in P}\xi_f f(\theta),
\]
since applying $g$ replaces $g(\xi_f)$ by $\xi_{gf}-\xi_g$. Apply \eqref{eq:descent-step} coordinatewise with $u=u_{\beta-i-1}$, subtracting a $K$-vector without changing the equation. The resulting poles are at most $u_{\beta-i}$, using at this step the map prescribed above. Proceed upwards and repeat for every column. The diagonal blocks are identities, and columns from $V_0$ need no adjustment.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:filtration}]
A nonzero module in characteristic $p$ for a finite $p$-group has a nonzero fixed vector. For a nontrivial group take a central element of order $p$ (by the class equation), whose difference from the identity has $p$-th power zero, and apply induction for the quotient on its nonzero kernel. In particular $V^P\ne0$, and successive application to quotient modules gives a full flag with trivial quotients. If $l=1$, or more generally if $P$ acts trivially on all of $V$, a basis of constant invariant columns has determinant valuation $0<el$, contradicting Lemma~\ref{lem:lattice}. Hence $l\ge2$.

Suppose that $D<A_p(n)$ for some filtration as in Lemma~\ref{lem:triangular}. Multiply the columns of $\Omega$ outside the first block by a $K$-uniformizer. Since its $L$-value is $e$, all columns are now integral, and they remain invariant. Since $\det\Omega=1$, the determinant valuation is $(l-\dim V_0)e<le$. This contradicts Lemma~\ref{lem:lattice}. The full flag gives $n=l-1$, and the choices $s=0,n$ give the comparison with $\kappa_{p,l}$. Moreover $A_p(n)$ is nonincreasing, because for fixed $s$ with positive numerator the denominator increases with $n$, and the new endpoint $s=n+1$ cannot improve the previous maximum, since its numerator is smaller and its denominator larger than those of $s=n$ for $A_p(n)$.

We use the Riemann--Hurwitz formula in the form of \cite[Definition~2.3 and Lemma~2.4(1)--(2)]{HOPS}. For a finite separable connected Galois cover of smooth projective curves over $k$, $2g(Y)-2$ is the degree times the canonical degree of the base, plus the contribution $[G:I]\sum_{i\ge0}(|I_i|-1)$ at each branch value with inertia $I$. Here there is one branch value, $X$ has genus zero and $P_0=P_1=P$, so
\begin{equation}\label{eq:RH}
 2g(Y)-2=[G:P](S-2),\qquad e\delta=S-2.
\end{equation}
For $g(Y)\ge2$, $S$ is an integer at least three, whence $S+h-1\le2S\le6(S-2)$. This yields \eqref{eq:delta-bound}.
\end{proof}

\section{Dimensions, jumps and fixed inertia}\label{sec:dimensions}

We translate the filtration estimate into bounds involving representation dimensions and ramification jumps.

\begin{corollary}\label{cor:modules}
Among nonzero modules without nonzero $G$-invariant vectors one can take in Theorem~\ref{thm:filtration} a nontrivial simple module of least dimension. Such a module exists exactly when $G$ is not a $p$-group. One can also use a module without nonzero invariants of any quotient of $G$, keeping the original $|G|$ and inertia. If $G$ is not a $p$-group, embeddings into $\GL_m(k)$ or $\PGL_m(k)$ give the numerical bounds of Theorem~\ref{thm:filtration} with $l=m$ or $l=m^2$, respectively.
\end{corollary}

\begin{proof}
A simple submodule of $V$ cannot be trivial, and conversely a nontrivial simple module has zero invariant space. Inflation preserves that space. If a faithful module has only trivial composition factors, a composition series puts its image in upper unitriangular form. Every such matrix has $p$-power order, since $(1+\mathfrak n)^{p^t}=1+\mathfrak n^{p^t}$ for nilpotent $\mathfrak n$. Cauchy's theorem then forces $G$ to be a $p$-group. Apply this to the regular module for existence. The converse follows by the fixed-vector argument in the proof of Theorem~\ref{thm:filtration}. For a linear embedding use a nontrivial simple factor. For a projective embedding first use conjugation on $\mathrm M_m(k)$, a faithful linear representation since the matrices commuting with all matrix units are scalar. In both cases use the monotonicity of the bounds in the dimension.
\end{proof}

\begin{corollary}\label{cor:numerical}
Under the hypotheses of Theorem~\ref{thm:filtration} write $A=A_p(l-1)$, or use the stronger filtration choice there. In every genus $P_2\ne1$ and $S\ge\max\{\lceil eA/2\rceil,\lceil eA\rceil-h+1\}$. If $g(Y)\ge2$, put
\[
 S_*\coloneqq(p-1)\left\lceil\frac3{p-1}\right\rceil,\qquad
 B\coloneqq\frac A2\left(1-\frac2{S_*}\right).
\]
Then $\delta\ge B\ge A/6$, with $B=A/4$ for $p=3$ and $B=A(p-3)/(2(p-1))$ for $p\ge5$. In particular
\[
 |G|\le\frac{2(g(Y)-1)}B\le\frac{12(g(Y)-1)}{\kappa_{p,l}}\le24l\,2^l(g(Y)-1),
\]
\[
 g(Y)\ge1+\left\lceil\frac{|G|B}2\right\rceil
 \ge1+\left\lceil\frac{|G|\kappa_{p,l}}{12}\right\rceil
 \ge1+\left\lceil\frac{|G|}{24l\,2^l}\right\rceil,
\]
\[
 S\ge\max\{\lceil e\kappa_{p,l}\rceil-h+1,\ 2+\lceil e\kappa_{p,l}/6\rceil\}
 \ge2+\left\lceil\frac e{12l\,2^l}\right\rceil.
\]
For $p\ge2(l-1)$ one has $|G|\le24(l-1)(g(Y)-1)$.
\end{corollary}

\begin{proof}
The assertions in every genus follow from $eA\le S+h-1\le2S$ and $A>0$. Each $|P_i|-1$ is divisible by $p-1$, so $S\ge S_*$ if $S\ge3$. Hence $\delta=(S/e)(1-2/S)\ge B$. The displayed inequalities follow from \eqref{eq:RH} and integrality, and $1/(l-1)-1/p\ge1/(2(l-1))$ in the indicated range of $p$.
\end{proof}

For a proposed lower filtration, let $H_1\supsetneq H_2\supsetneq\cdots$ be the distinct nontrivial groups among $P_2,P_3,\dots$, so that $H_1=H$, and suppose $H_j$ persists for $d_j$ consecutive integer levels. Then
\[
 (|H_1|-1)+\sum_j d_j(|H_j|-1)\ge eA.
\]
In particular, if $P_{j_1}\ne1=P_{j_1+1}$, then $eA\le j_1(h-1)$, since $S\le(j_1-1)(h-1)$. For fixed $P$ and genus at least two, put
\[
 \Theta\coloneqq\max\{3,\ \lceil eA/2\rceil,\ 2+\lceil eB\rceil,\ h-1,\ \lceil eA\rceil-h+1\},\qquad
 S_0\coloneqq(p-1)\left\lceil\frac{\Theta}{p-1}\right\rceil .
\]
If $h$ is unspecified, omit the last two entries of $\Theta$. The preceding bounds give $S\ge S_0$, so \eqref{eq:RH} gives
\begin{equation}\label{eq:genus-S0}
 g(Y)\ge1+\left\lceil [G:P](S_0-2)/2\right\rceil.
\end{equation}

\begin{proposition}\label{prop:normal-generation}
For a one-point cover, inertia normally generates the deck group. Under the hypotheses of Theorem~\ref{thm:filtration} genus zero is impossible, and genus one requires $p\in\{2,3\}$ and $eA\le4$. Consequently, for any group that is not a $p$-group and any realizable purely wild inertia $P$, Corollary~\ref{cor:numerical} and \eqref{eq:genus-S0} bound the actual least genus $\mu(G,P)$ when $p\ge5$, or whenever genus one is separately excluded. In the other cases they still apply to the minimum restricted to $g(Y)\ge2$, if that class is nonempty.
\end{proposition}

\begin{proof}
In the quotient by the normal closure of inertia the cover is unramified, because stabilizers downstairs are images of stabilizers upstairs, since the kernel acts transitively on each fibre of the quotient map. A connected unramified cover of $\mathbb P^1$ has degree one by $2g'-2=-2\deg$. In genus zero \eqref{eq:RH} forces $[G:P]$ to divide two. Then $P$ is normal, hence $P=G$, contrary to Corollary~\ref{cor:modules}. In genus one $S=2$, so $p-1\mid2$ and $eA\le2S=4$. More precisely, by the possible summands of $S$, for $p=3$ only $|P_2|=3$, $P_3=1$ is possible, and for $p=2$ one must have $|P_2|=|P_3|=2$, $P_4=1$.
\end{proof}

The bounds of Corollary~\ref{cor:numerical} that are independent of $P$ apply also when minimizing over all purely wild inertia with $g(Y)\ge2$, and without a cutoff if genus one is excluded for the whole class.

By \cite[Theorem~4.4]{HOPS}, every nontrivial quasi-$p$ group $G$ is the group of a one-point cover whose inertia groups are the Sylow $p$-subgroups of $G$. This theorem shows neither that $(G,P)$ is realizable for an arbitrary $p$-subgroup $P$ nor that Sylow inertia minimizes the genus. Realizability for a given $P$ is the wild part of Abhyankar's inertia conjecture \cite[Conjecture~4.2(1)]{HOPS}, which predicts that $(G,P)$ is realizable exactly when the conjugates of $P$ generate $G$. A lower bound for purely wild inertia alone need not bound $\mu(G)$.

\section{When inertia is automatic}\label{sec:forced}

For certain semidirect products the group determines the inertia up to conjugacy, so that a lower bound for prescribed inertia applies to every one-point cover.

\begin{theorem}\label{thm:forced-inertia}
Suppose $G=N\rtimes Q$ is quasi-$p$, $N\ne1$ is finite abelian of order prime to $p$, and $Q$ is a finite $p$-group. Then one-point covers with group $G$ exist and \emph{every} such cover has inertia conjugate to $Q$. The map $Y\to Y/N$ is étale. For every nontrivial character $\chi\colon N\to k^\times$ the bounds of Theorem~\ref{thm:filtration} and Corollary~\ref{cor:numerical} apply with $l=|Q\cdot\chi|$. In particular, for $p\ge5$,
\begin{equation}\label{eq:mu-lower}
 \mu(G)=\mu(G,Q)\ \ge\ 1+|N|\left\lceil\frac{|Q|B}{2}\right\rceil
 \ \ge\ 1+|N|\left\lceil\frac{|Q|\kappa_{p,l}}{12}\right\rceil
 \ \ge\ 1+\left\lceil\frac{|G|\kappa_{p,l}}{12}\right\rceil .
\end{equation}
The same holds for $p=2,3$ if genus one is excluded, for instance by $|Q|A_p(l-1)>4$. Otherwise the inequalities hold for covers of genus at least two.
\end{theorem}

\begin{proof}
Raynaud's affine-line theorem \cite{R}, in the form of \cite[Theorem~2.3]{GHIOPS}, states that a finite group occurs as the group of a connected finite étale Galois cover of $\mathbb A^1_k$ exactly when it is quasi-$p$. For $G$ the smooth completion of such a cover branches at $\infty$ since $G\ne1$.

Let $I$ be any inertia group in any such cover. Its image normally generates $Q$ by Proposition~\ref{prop:normal-generation}, hence is all of $Q$, because a maximal subgroup of a finite $p$-group is normal. Since $I_1$ has index prime to $p$ in $I$, its image is also $Q$, and it intersects $N$ trivially. The subgroups $I_1$ and $I\cap N$ are normal in $I$ and have trivial intersection, so they commute.

In additive notation $N=[Q,N]$, the subgroup generated by the $\gamma\nu-\nu$ ($\gamma\in Q$, $\nu\in N$). Otherwise $N/[Q,N]$ would be a nontrivial prime-to-$p$ quotient of $G$, impossible for a group generated by $p$-subgroups. The norm $\sum_{\gamma\in Q}\gamma$ kills $[Q,N]$ and acts by $|Q|$ on $N^Q$. Since multiplication by $|Q|$ on $N$ is invertible, $N^Q=0$. Conjugation on $N$ factors through $Q$ since $N$ is abelian, so $I\cap N\subseteq N^Q$ by commutation with $I_1$. It follows that $I=I_1\simeq Q$ is a Sylow subgroup, hence conjugate to $Q$. All stabilizers meet $N$ trivially, proving étaleness. This extends the observation of \cite[Lemma~4.1]{GHIOPS} for elementary abelian $N$ and $Q=C_p$.

Nontrivial characters exist by taking a quotient of $N$ of prime order $\ell\ne p$ and using roots of unity in $k$. On basis vectors $[\psi]$ indexed by $\psi\in Q\cdot\chi$ let $\nu[\psi]=\psi(\nu)[\psi]$ and $\gamma[\psi]=[\gamma\psi]$, with $(\gamma\psi)(\nu)=\psi(\gamma^{-1}\nu)$. These satisfy the relations of the semidirect product, and no weight is trivial, so the module has no $N$-invariants. By étaleness $g(Y)-1=|N|(g(Y/N)-1)$. Combining this with $\delta\ge B$ in genus at least two, from Corollary~\ref{cor:numerical}, and rounding on the quotient gives \eqref{eq:mu-lower}, using Proposition~\ref{prop:normal-generation}.
\end{proof}

Genus zero is impossible in this family, and no nontrivial connected cover of $\mathbb P^1$ is unramified. Hence the unrestricted least genus of \cite{GHIOPS} and the least \emph{positive} genus of \cite{PS} coincide. In \eqref{eq:mu-lower} the character can be chosen to minimize the orbit size.

\section{An exact formula on adjoining a direct factor}\label{sec:product}

The quotient formula \eqref{eq:quotient-displacement} also permits a construction attaining a relative minimum. It does not use the representation hypothesis.

\begin{proof}[Proof of Theorem~\ref{thm:product}]
Put $Z=Y/R$. Then $Y\to Z$ has full inertia $R$ at the $[G:P]$ points of $Z$ over $\infty$ and is unramified elsewhere, since the prescribed inertia contains $R$. Each local different exponent of $Y\to Z$ is at least $2(r-1)$ because the first two lower groups are $R$, with equality exactly for weak ramification. The Riemann--Hurwitz formula gives
\[
 2g(Y)-2\ge r(2g(Z)-2)+2[G:P](r-1),
\]
which gives the lower bound in \eqref{eq:product} and its equality conditions.

To attain it, start with any minimizing $Z$ and adjoin the factors $C_p$ of $R$ one at a time. At a given stage let $L/K$ be the completed extension at infinity for the current cover, with $K=k((1/x))$ for the affine coordinate $x$. There exists $c\in k^\times$ such that $T^p-T=cx$ has no solution in $L$. Indeed, for each $c$ admitting a root $y_c\in L$, the map $\sigma\mapsto\sigma(y_c)-y_c$ is a homomorphism from the finite local group to $\Fp$, independent of the root. Equal homomorphisms for distinct $c,c'$ would put $y_c-y_{c'}$ in $K$, impossible since a pole of $\upsilon^p-\upsilon$ for $\upsilon\in K$ has order divisible by $p$ and $(c-c')x$ has pole order one. There are finitely many homomorphisms and $k$ is infinite.

By Artin--Schreier theory, absence of a root gives degree $p$ over $L$, and hence over the current global function field embedded in $L$. The new cyclic cover of the base is étale off infinity, its equation being monic with derivative $-1$. At infinity it is totally ramified of degree $p$, since the pole of order one forces the ramification index to be divisible by $p$. The root has valuation $-1$ upstairs, so its reciprocal is a uniformizer, and every nonidentity translation has displacement of value two on it. The compositum therefore has the direct product group globally and the full product inertia locally, because the degrees multiply in both fields and the residue field is algebraically closed. Its smooth projective model is the next cover, with no extra branch value, since finite étale covers are closed under fibre products on the affine open set.

At the end the group and the inertia are the required products. For each new cyclic projection of $I$ the quotient is weakly ramified by construction. In \eqref{eq:quotient-displacement} all representatives of a nonidentity coset have displacement at least two, and their average is two, so each displacement is two. It follows that $I_2$ maps trivially to every new cyclic factor, so $R\cap I_2=1$. This gives equality in the lower bound.

For any minimizing cover $R\cap I_2=1$, so a nonidentity coset of $R$ in $I$ contains at most one element of $I_2$. By \eqref{eq:quotient-displacement} it contains one exactly when the quotient displacement $d$ of the coset exceeds two, and this element has displacement $2+r(d-2)$, since the other $r-1$ have displacement two. For $j\ge2$ the inequality $2+r(d-2)\ge j+1$ is equivalent to $d\ge2+\lceil(j-1)/r\rceil$. Together with injectivity on $I_2$ this proves \eqref{eq:filtration-projection}.
\end{proof}

We next construct the base covers needed for explicit minima. For a projective curve, the distinction between the abelian and the full pro-$\ell$ quotient of its fundamental group is essential here, as the quaternion example in Section~\ref{sec:boundaries} shows.

\begin{lemma}\label{lem:base-covers}
Let $Z\to\mathbb P^1_k$ be a one-point cyclic cover of degree $p$ with $g(Z)>0$. Let $\ell\ne p$ be prime and let $N$ be a finite abelian $\ell$-group with
\[
 \dim_{\mathbb F_\ell}(N/\ell N)=a\coloneqq\ord_p(\ell).
\]
Fix an action of $C_p$ on $N$ for which $N\rtimes C_p$ is quasi-$p$. There is a connected étale $N$-cover of $Z$ whose composite with $Z\to\mathbb P^1$ is Galois with this semidirect product group, upon a suitable identification of $C_p$ with the deck group of $Z$.
\end{lemma}

\begin{proof}
Write $\Delta=\Aut(Z/\mathbb P^1)$. The unique point $\infty_Z$ of $Z$ over infinity is fixed by $\Delta$, since its nontrivial inertia has order $p$. Let $\ell^d$ be the exponent of $N$, and let $\Pi$ be the maximal abelian quotient of $\pi_1^{\mathrm{\acute et}}(Z,\infty_Z)$ of exponent dividing $\ell^d$. Then
\[
 \Pi\simeq (\mathbb Z/\ell^d)^{2g(Z)}.
\]
Indeed, by \cite[Exp.~XIII, Corollaire~2.12]{SGA1} the maximal prime-to-$p$ quotient of the fundamental group of the smooth proper connected curve $Z$ over $k$ has a pro-prime-to-$p$ presentation by $2g(Z)$ generators and the single relation that the product of their paired commutators is one. This relation vanishes in abelian quotients, and $\ell\ne p$.

By the Galois correspondence for finite étale covers \cite[Exp.~V, Théorème~4.1 and \S7]{SGA1}, the regular $\Pi$-set gives a connected étale Galois cover $W\to Z$ with deck group $\Pi$. Choose a point $w$ of $W$ above $\infty_Z$. Each $\tau\in\Delta$ lifts uniquely to an automorphism of $W$ fixing $w$. Indeed, the pulled-back pointed cover corresponds to the same subgroup, the kernel defining $\Pi$ being characteristic, and a pointed isomorphism of connected covers is unique by transitivity. The lifts compose by uniqueness. They normalize $\Pi$ and give $|\Delta||\Pi|$ automorphisms over the line, which is the full degree. Thus $W\to\mathbb P^1$ is Galois with group $\Pi\rtimes\Delta$, the action on $\Pi$ being \emph{conjugation by these lifts}. The only branch value is infinity, and the inertia at $w$ is precisely the lifted $\Delta$, since $W/Z$ is étale.

By Proposition~\ref{prop:normal-generation} this $\Delta$ normally generates $\Pi\rtimes\Delta$, so $\Pi=[\Delta,\Pi]$, as otherwise the projection to $\Pi/[\Delta,\Pi]$ kills $\Delta$ but is nontrivial. Likewise $N=[C_p,N]$ because $N\rtimes C_p$ is quasi-$p$, as in the proof of Theorem~\ref{thm:forced-inertia}. Therefore neither $\Pi/\ell\Pi$ nor $N/\ell N$ has a trivial simple quotient. Both are nonzero, the first because $g(Z)>0$.

For a generator of a cyclic group of order $p$, the simple modules over $\mathbb F_\ell$ correspond to the irreducible factors of $T^p-1$, because a simple module is cyclic over $\mathbb F_\ell[T]$ with maximal annihilator. Apart from $T-1$, the roots are primitive $p$-th roots of unity, and each Frobenius orbit has length $a$, since $\ell^a\equiv1\pmod p$ first holds at this exponent. Thus every nontrivial simple module has dimension $a$, and all of them are equivalent up to raising the generator to a power prime to $p$, which acts transitively on primitive roots. A simple quotient of $N/\ell N$ already has its full dimension, so $N/\ell N$ is simple. Choose a simple quotient of $\Pi/\ell\Pi$ and an isomorphism $\Delta\simeq C_p$ matching it to $N/\ell N$. With this identification we have a $\Delta$-equivariant surjection $\bar f\colon\Pi/\ell\Pi\to N/\ell N$.

Lift $\bar f$ to a homomorphism $f_0\colon\Pi\to N$ by lifting the images of a free $\mathbb Z/\ell^d$-basis of $\Pi$, which is possible since $\ell^dN=0$. Set
\[
 f(\alpha)=p^{-1}\sum_{\tau\in\Delta}\tau^{-1}f_0(\tau\alpha)\qquad(\alpha\in\Pi),
\]
where $p^{-1}$ denotes the inverse of multiplication by $p$ on $N$. Reindexing gives $f(\tau'\alpha)=\tau' f(\alpha)$ for $\tau'\in\Delta$, and each summand reduces to $\bar f(\bar\alpha)$, so $f$ induces $\bar f$. Hence $N/f(\Pi)=\ell(N/f(\Pi))$, which after $d$ iterations forces $N/f(\Pi)=0$. The kernel of $f$ is normal in $\Pi\rtimes\Delta$, so $W/\ker f\to Z$ is the required connected étale cover, and the composite group is $(\Pi/\ker f)\rtimes\Delta\simeq N\rtimes C_p$ with the specified action.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:minima}]
The product $G\times R$ is $N\rtimes(Q\times R)$ with $R$ acting trivially on $N$, and it is quasi-$p$ because both direct factors are. Theorem~\ref{thm:forced-inertia} therefore forces the two inertia choices in \eqref{eq:product}, which proves \eqref{eq:mu-product-fixed}, since $[G:Q]=|N|$.

For \eqref{eq:exact-minima} first take $R=1$. In characteristic two the inversion group is generated by involutions, because every element in the nonidentity coset is an involution and their products give the kernel. Thus Theorem~\ref{thm:forced-inertia} applies in both cases. In any cover with this group, $Y\to Z=Y/N$ is étale of degree $|N|>1$, so $g(Y)-1=|N|(g(Z)-1)$ and $g(Z)\ge1$. The cyclic quotient $Z\to\mathbb P^1$ of degree $p$ has one branch value, full inertia and one lower jump $j\ge1$, and \eqref{eq:RH} gives $2g(Z)=(p-1)(j-1)$. Thus $j\ge2$ for odd $p$, while for $p=2$ we need $j\ge3$.

Put $j_0=2$ for odd $p$ and $j_0=3$ for $p=2$. The smooth projective model of $y^p-y=x^{j_0}$ over the $x$-line realizes $j=j_0$. Indeed, $p\nmid j_0$ excludes a rational root by the pole order at infinity, and as in Theorem~\ref{thm:product} the translations give degree $p$ and there is no affine branch point. At infinity $p\,v(y)=j_0\,v(x)$ forces total ramification, with $v(x)=-p$ and $v(y)=-j_0$. Choose integers $1\le u<p$ and $u'$ with $-uj_0-u'p=1$. On the uniformizer $y^ux^{u'}$, translation by $c\in\Fp^\times$ has displacement of value $1+j_0$, since $(1+c/y)^u-1$ has initial term $uc/y$. This proves the jump assertion. The genus is $(p-1)/2$ for odd $p$, and one for $p=2$. Lemma~\ref{lem:base-covers} applies in both cases, since $\ord_2(\ell)=1$ for $p=2$. It gives attainment for the fixed group, with genus $1+|N|(p-3)/2$ for odd $p$ and one for $p=2$.

Substitution in \eqref{eq:mu-product-fixed} gives \eqref{eq:exact-minima}. At the base minimum \eqref{eq:RH} gives $S=p-1$ for odd $p$ and $S=2$ for $p=2$. The base inertia has order $p$, so all nontrivial terms of $S$ contribute $p-1$, and \eqref{eq:filtration-projection} gives exactly the stated persistence.
\end{proof}

For example, $G=S_3=C_3\rtimes C_2$ in characteristic two gives $\mu(S_3\times(C_2)^b)=3\cdot2^b-2$.

\section{Boundaries of the hypotheses}\label{sec:boundaries}

We examine the genus, inertia and module hypotheses of Theorem~\ref{thm:filtration} separately, and prove Proposition~\ref{prop:quaternion}.

\subsection{Genus one}
The restriction to $g(Y)\ge2$ in \eqref{eq:delta-bound} cannot be removed. For a prime $\ell\ne p$, at $p=3$ take a group $(C_\ell)^{\ord_3(\ell)}\rtimes C_3$ furnished by \cite[Theorem~4.2(1)--(2)]{GHIOPS}, and at $p=2$ take $C_\ell\rtimes C_2$ from \cite[Theorem~4.3(1)--(2)]{GHIOPS}. Both have genus-one covers. They are quasi-$p$ by the affine-line theorem, so Theorem~\ref{thm:forced-inertia} applies, with $e=p$. Every nontrivial character orbit has length $p$, since its length divides $p$ and cannot be one. Thus the required module exists, $S=2$, $h=p$ and $D=(p+1)/p$, but $\delta=0$.

\subsection{Mixed inertia}
For $p\ge5$ we use Bouw and Pries \cite[Theorem~3.2, \S3.1]{BP}. For $G=\PSL_2(p)$, $m_0=(p-1)/2$, $n_0\mid m_0$, $1\le a'\le n_0$ and $\gcd(a',n_0)=1$, their theorem realizes inertia $C_p\rtimes C_{n_0}$ and lower jump $j$ whenever $p\nmid j$, $j\equiv a'\pmod{n_0}$ and $j\ge a'(m_0+1)$. Take $n_0=m_0$, $a'=1$ and $j=m_0+1<p$. The different exponent is $pm_0-1+(p-1)j$, since the wild subgroup has order $p$ through level $j$. Thus
\[
 \delta=\frac{pm_0-1+(p-1)(m_0+1)}{pm_0}-2=\frac{p-3}{p(p-1)},\qquad
 g(Y)=\frac{(p-1)^2}{4},
\]
using $|G|=p(p^2-1)/2$ (choose a nonzero first column and one of $p$ second columns giving determinant one, then divide by the center of order two). Conjugation on $\mathfrak{sl}_2(k)$ factors through $G$. A matrix commuting with $\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}$ and its transpose commutes with both elementary nilpotent matrices and is scalar, and a scalar of trace zero is zero here. Thus $l=3$ for every $p$, whereas $\delta\to0$ as $p\to\infty$.

\subsection{The module hypothesis}
Even with purely wild inertia there is no linear bound for $|G|$ in terms of the genus at fixed $p$ for all deck groups, as a family studied by Lehr and Matignon \cite[Theorem~1.1(c), Corollary~3.5]{LM} shows. Let $q>1$ be a power of $p$, and take the smooth projective model of
\[
 y^p-y=x^{q+1}.
\]
The pole order $q+1$ is prime to $p$, so the pole and translation argument of Theorem~\ref{thm:product} gives a cyclic cover of degree $p$ of the $x$-line, totally ramified only at infinity. There $v(x)=-p$ and $v(y)=-(q+1)$. Choose integers $1\le u<p$ and $u'$ with $-u(q+1)-u'p=1$. On the uniformizer $y^ux^{u'}$, the translation $y\mapsto y+c$ for $c\in\Fp^\times$ has displacement of value $1+q+1$, by expanding $(1+c/y)^u-1$. Hence the jump is $q+1$, and $g(Y)=(p-1)q/2$ by \eqref{eq:RH}.

Each of the $q^2$ distinct solutions $\omega$ of $\omega^{q^2}=-\omega$ gives a translation $x\mapsto x+\omega$ that lifts to the curve. Add to $y$ the polynomial $\sum_{p^i<q}(-\omega^qx)^{p^i}+c_\omega$, where $c_\omega^p-c_\omega=\omega^{q+1}$. Its $p$-th power minus itself is $\omega x^q+\omega^q x+\omega^{q+1}$, as required. These $\omega$ form an additive group, and the group of all their lifts has kernel $C_p$ and order $pq^2$. Its quotient curve is rational, because after the translations of $y$ the invariant of the translations of $x$ is $x^{q^2}+x$, of degree $q^2$. No nonidentity lift fixes an affine point, and infinity is fixed by all of them. For large $q$ the genus is at least two and $|G|/g(Y)$ is unbounded. The group is a $p$-group, so it admits no module as in Theorem~\ref{thm:filtration}.

\subsection{The quaternion example}

\begin{proof}[Proof of Proposition~\ref{prop:quaternion}]
For abelian $N$ the Frattini subgroup is $\ell N$, because the maximal subgroups are the kernels of the nonzero linear forms on $N/\ell N$. Thus the abelian case is exactly \eqref{eq:exact-minima} at $r=1$.

Now take $N=Q_8=\{\pm1,\pm i,\pm j,\pm k\}$ with $i^2=j^2=k^2=ijk=-1$. Cyclic permutation of $i,j,k$ respects the relations and has order three. The three cyclic subgroups of order four are all the maximal subgroups, so $\Phi(Q_8)=\{\pm1\}$ and $Q_8/\Phi(Q_8)\simeq C_2^2$ has rank $2=\ord_3(2)$. For a generator $t$ sending $i$ to $j$ and $j$ to $k$, the normal closure of $t$ contains $tit^{-1}i^{-1}=k$ and $tjt^{-1}j^{-1}=i$. Hence it contains $Q_8$, and the group is quasi-$3$. The proposed genus is $1+8(3-3)/2=1$.

Suppose such a cover $Y$ of genus one existed. The cyclic quotient $Z=Y/Q_8\to\mathbb P^1$ of degree three must branch, and hence is totally ramified at infinity, with just one point there. Thus $Y\to Z$ is tame of degree eight with at most one branch value. Its total different contribution $d$ is zero or $8(1-1/e')\le7$ for an inertia order $e'\mid8$. Consequently $0=8(2g(Z)-2)+d$ forces $g(Z)=1$ and $d=0$. But by \cite[Exp.~XIII, Corollaire~2.12]{SGA1}, applied with genus one and no punctures, every étale Galois group of $Z$ of order prime to three is generated by two commuting elements. It cannot be $Q_8$.
\end{proof}

This also shows why a free nonabelian pro-$\ell$ quotient cannot be assumed in the construction in \cite[proof of Proposition~6.7]{PS}. At $(p,\ell)=(3,2)$ the smooth projective model of $y^3-y=x^2$ has genus one, so its fundamental group cannot surject onto a free pro-$2$ group of rank two, which maps onto $Q_8$.


\begin{thebibliography}{GHIOPS}
\bibitem[BP]{BP} Irene I. Bouw and Rachel J. Pries, \emph{Rigidity, reduction, and ramification}, Math. Ann. \textbf{326} (2003), 803--824, \S3.1, Theorem 3.2.
\bibitem[GHIOPS]{GHIOPS} Linda Gruendken, Laura Hall-Seelig, Bo-Hae Im, Ekin Ozman, Rachel Pries and Katherine Stevenson, \emph{Semi-direct Galois covers of the affine line}, arXiv:0910.4695v2 (2010), Introduction p. 2, Theorem 2.3, Lemma 4.1, Theorems 4.2--4.3.
\bibitem[HOPS]{HOPS} David Harbater, Andrew Obus, Rachel Pries and Katherine Stevenson, \emph{Abhyankar's conjectures in Galois theory: current status and future directions}, arXiv:1408.0859v2 (2017), Definition 2.3, Lemma 2.4, Conjecture 4.2, Theorem 4.4, Question 8.1 p. 32.
\bibitem[KM]{KM} Manish Kumar and Poulami Mandal, \emph{The minimum genus of Galois covers of curves}, arXiv:2606.10638v1 (2026), \S5, Proposition 5.4, Remark 5.5, Theorem 5.6.
\bibitem[LM]{LM} Claus Lehr and Michel Matignon, \emph{Automorphisms groups for $p$-cyclic covers of the affine line}, arXiv:math/0307031v1 (2003), Theorem 1.1 and Corollary 3.5.
\bibitem[PS]{PS} Rachel Pries and Katherine Stevenson, \emph{A survey of Galois theory of curves in characteristic $p$}, arXiv:1004.2267v1 (2010), Question 6.5 p. 14 and Proposition 6.7 pp. 14--15.
\bibitem[R]{R} Michel Raynaud, \emph{Revêtements de la droite affine en caractéristique $p>0$ et conjecture d'Abhyankar}, Invent. Math. \textbf{116} (1994), 425--462.
\bibitem[Serre]{Serre} J.-P. Serre, \emph{Local Fields}, translated by M. J. Greenberg, Graduate Texts in Mathematics \textbf{67}, Springer, 1979.
\bibitem[SGA1]{SGA1} A. Grothendieck (dir.), \emph{Revêtements étales et groupe fondamental (SGA 1)}, Lecture Notes in Mathematics \textbf{224}, Springer (1971), recomposed and annotated edition arXiv:math/0206203v2 (2004), Exp. V, Théorème 4.1 and \S7; Exp. XIII, Corollaire 2.12.
\end{thebibliography}
\end{document}